\documentclass[11pt,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=1.2in]{geometry}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Almost linear heat smoothing on the Hamming cube for exponents at least two}}
\newcommand{\E}{\mathbb E}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\begin{document}
\title[Heat smoothing on the Hamming cube]{Almost linear heat smoothing on the Hamming cube for exponents at least two}
\author{Bart Cortooms}
\thanks{ORCID 0009-0008-6990-7790}
\date{17 December 2026}
\subjclass[2020]{Primary 42C10; Secondary 46E30, 60E15}
\keywords{Hamming cube, heat semigroup, tail spaces, hypercontractivity}
\begin{abstract}
Let $f$ be a function on the discrete cube $\{-1,1\}^n$ whose Fourier
expansion has no terms of degree less than $d$, and let $e^{-tD}$ be the
heat semigroup. For every $2\le p<\infty$ and every $t\ge0$ we prove that
$\|e^{-tD}f\|_p\le e^{-\lambda t}\|f\|_p$, where
$\lambda=\frac{p-1}{256p^2}\,d/L(d)^2$ and $L(d)=1+\lfloor\log_2d\rfloor$,
with no multiplicative constant in front. It follows that
$\|Df\|_p\ge\lambda\|f\|_p$. Both bounds hold for functions with values in
a Hilbert space. The heat smoothing conjecture of Mendel and Naor asks for
rate $c_pd$; this proves it for $p\ge2$ up to the factor $L(d)^2$. The best
earlier bounds valid for every $d$ had $d^{1/2}$ or $d^{2-\alpha_p}$, with
$2-\alpha_p<1$ for $p>2$, in place of $d$. The proof tests the smoothed function
against a power of a polynomial of low degree. A random restriction bounds
the pairing at every noise rate, and an elementary inequality for signed
measures under repeated binomial thinning converts these bounds into decay.
A second proof replaces the thinning step by the maximum principle in a
small sector with vertex at $1$. In the other direction, for each fixed $p$ no bound of this form can have
rate larger than $(\frac2p+o(1))\,d$, so what remains is the factor
$L(d)^2$ and an absolute constant. The heat and generator bounds, including
the case of values in a Hilbert space, are verified in Lean~4.
\end{abstract}
\maketitle

\section{Statement}
Use the uniform probability measure on $\{-1,1\}^n$. For $S\subseteq[n]$
write $\chi_S(x)=\prod_{i\in S}x_i$ and $\widehat f(S)=\E f\chi_S$. The
number operator $D$ and the noise operators $T_z$, $z\in\mathbb C$, are
given by
\[
 D\chi_S=|S|\chi_S,\qquad T_z\chi_S=z^{|S|}\chi_S,\qquad e^{-tD}=T_{e^{-t}} .
\]
A function $f$ is a \emph{$d$-tail} if $\widehat f(S)=0$ whenever $|S|<d$.
Write $L(d)=1+\lfloor\log_2d\rfloor$.

\begin{thm}\label{main}
For every $2\le p<\infty$, every $1\le d\le n$ and every $d$-tail $f$ with
values in a real or complex Hilbert space,
\begin{equation}\label{pair}
 \re\,\E\ip{\|f\|^{p-2}f}{Df}\ \ge\ \lambda_{p,d}\,\|f\|_p^p,
 \qquad
 \lambda_{p,d}=\frac{p-1}{256\,p^2}\,\frac{d}{L(d)^2} .
\end{equation}
The vector in the first slot is zero where $f$ vanishes. Consequently
\begin{equation}\label{heat}
 \|e^{-tD}f\|_p\le e^{-\lambda_{p,d}t}\|f\|_p\quad(t\ge0),
 \qquad
 \|Df\|_p\ge\lambda_{p,d}\|f\|_p .
\end{equation}
\end{thm}

In words: on $d$-tails the heat semigroup contracts $L^p$ at exponential
rate at least $\lambda_{p,d}$, starting from time zero, and the generator
is bounded below by the same number. A single character $\chi_S$ with
$|S|=d$ decays at rate exactly $d$, so no rate larger than $d$ is possible,
and $\lambda_{p,d}$ falls short of $d$ by the factor $256p^2L(d)^2/(p-1)$.

\subsection*{Earlier work}
Mendel and Naor \cite[Remark 5.5]{mn} asked, for scalar functions, whether
$\|e^{-tD}f\|_p\le e^{-c_pdt}\|f\|_p$ for $d$-tails, and whether
$\|Df\|_p\ge c_pd\|f\|_p$. For $p\ge2$ they record, following Meyer, the
rate $c_p\,d\min\{t,t^2\}$, which gives $\|Df\|_p\ge c_p\sqrt d\,\|f\|_p$
\cite[Lemma 5.4]{mn}. Heilman, Mossel and Oleszkiewicz \cite{hmo} proved
the conjecture for $d=1$ and all $1<p<\infty$, and at every level for
functions with values in $\{-1,0,1\}$.
Eskenazis and Ivanisvili \cite[Theorem 11]{ei} proved an explicit
estimate with constant one in front, and Ivanisvili and Nazarov
\cite[Corollary 1.1]{in} state the bound
$\|e^{-tD}f\|_p\le c_1e^{-c_2d\min\{t,t^{1/(2-\alpha_p)}\}}\|f\|_p$ and
deduce $\|Df\|_p\ge c_3d^{\,2-\alpha_p}\|f\|_p$, where
$\alpha_p=1+\frac2\pi\arctan\frac{|p-2|}{2\sqrt{p-1}}\in[1,2)$. Domelevo
et al.\ \cite[Proposition 1.8]{ddfkosw} proved a version with different
norms on the two sides. For $1<p<2$ the note \cite{hi}, whose proofs were
produced by AI, gives counterexamples. The manuscript \cite{ivh} of 10 December 2026 states that
for $p>2$ the conjecture and its weak form remain open, and proves them
on levels $d\ge\theta n$ for certain exponents. In all of these the
exponent of $d$ in a bound valid at every level and for small times is
at most $\max\{2-\alpha_p,\tfrac12\}<1$ when $p>2$. Theorem~\ref{main}
gives $d/L(d)^2$.

The dependence $(p-1)/p^2\asymp1/p$ on $p$ cannot be improved for a bound
with constant one in front. For $d=1$ this is the content of \cite[Remark 3.4]{hmo}, where a
Gaussian example has ratio tending to $4(p-1)/p^2$, and
Theorem~\ref{upper} below shows that for each
fixed $p$ the rate is at most $(\frac2p+o(1))\,d$ as $d\to\infty$. We
do not know whether the factor $L(d)^2$ is necessary.
We searched for earlier proofs of a rate of the form
$d/\mathrm{polylog}(d)$ and found none. No assertion of priority is made
beyond that comparison. Theorem and remark numbers in citations
are those of the arXiv versions.

\subsection*{The main estimate}
For real $u$ and $\beta>0$ put $M_\beta(u)=\sgn(u)|u|^\beta$, with
$M_\beta(0)=0$. For a real $d$-tail $f$ with $\|f\|_p=1$ write
\[
 H=M_{p/2}(f),\qquad E=\E\,H\,DH .
\]
Then $\|H\|_2=1$. We shall prove
\begin{equation}\label{energy}
 E\ >\ \frac{d}{1024\,L(d)^2} .
\end{equation}
The right-hand side does not depend on $p$. Note that $H$ is not a
$d$-tail. The proof does not need it to be: it tests $T_zf$, which is a
$d$-tail, against a power of the low-degree part of $H$.

Throughout, $q=p/(p-1)$ and $b=2/q$, so that $1\le b<2$ and $bq=2$.

\subsection*{Idea of the proof}
A two-point inequality, the lower bound in \eqref{twopoint} of Section~4, reduces
\eqref{pair} to the statement \eqref{energy} in $L^2$: the function
$H=M_{p/2}(f)$ has large Dirichlet energy. If $H$ were a $d$-tail this
would be trivial, with $E\ge d$. In general it is not, because taking a power destroys
the condition on the Fourier expansion. The work lies in showing that the
energy of $H$ still feels that $f$ is a $d$-tail.

Suppose that $E$ is small. Two things follow. First, $H$ is close in $L^2$
to its part $g$ of degree at most $k$, with error at most
$\sqrt{E/(k+1)}$, and therefore $\Phi(f)=M_{p-1}(f)=M_b(H)$ is close in
$L^q$ to $M_b(g)$. Secondly, a little noise hardly changes the correlation
of $f$ with $\Phi(f)$: by \eqref{near} in Section~4,
$\E\,\Phi(f)\,T_{1-u}f\ge1-2uE$ for $0\le u\le1$. So
$\E\,M_b(g)\,T_{1-u}f$ is close to one as long as $uE$ and $E/(k+1)$ are
small.

The tail condition pulls the other way. For any $h$ the polynomial
\[
 z\mapsto\E\,h\,T_zf=\sum_S\widehat f(S)\widehat h(S)z^{|S|}
\]
has no terms of degree less than $d$, so one expects it to be small at $z=1-u$ once
$ud$ is large. For $h$ in $L^2$ this is immediate, since
$|\E\,h\,T_zf|\le|z|^d\|h\|_2\|f\|_2$. But $M_b(g)$ has norm at most one only in $L^q$, where $q\le2$ (its $L^2$
norm can be as large as $3^k$), and decay uniform over the unit ball of
$L^q$ is, by duality, a bound of the form \eqref{heat}, which is what we
are trying to prove. What saves the
argument is that $g$ has low degree. Sections~2 and~3 give \eqref{decay} in Section~3:
the correlation of $M_b(g)$ with $T_{1-u}f$ is at most $e^{-1/2}$ when
$u=2^{-J}$ is about $L(d)/d$ and $k$ is about $d/(4L(d)^2)$. For these $u$ and $k$ the
two estimates contradict each other unless $E$ exceeds a constant times
$d/L(d)^2$.

The decay \eqref{decay} is proved in two steps. Let $h=M_b(g)$. The
numbers $\mu(S)=\widehat f(S)\widehat h(S)$ form a signed measure on sets,
and we have no useful bound for its total variation. Section~2 shows that
the variation is controlled after a random erasure: if each coordinate is kept with
probability $\delta$, the distribution $\nu_\delta$ of the number of
surviving coordinates of $S$ has total variation
$\sum_l|\nu_\delta(l)|\le e^{2k\delta}$. The
proof restricts $f$ and $g$ to a random subcube, where the Cauchy--Schwarz
inequality and Parseval's identity can be used, and the low degree of $g$
enters through hypercontractivity: on a subcube spanned by a proportion
$\delta$ of the coordinates, passing from the $L^2$ norm of $g$ to its
$L^{2b}$ norm costs at most $(1+2\delta)^k$ in mean square. The mass of
$\nu_\delta$ at zero is exactly $\E\,h\,T_{1-\delta}f$.

Section~3 concerns signed measures on the integers only. The measure
$\nu_1$ lives on levels at least $d$; the measures $\nu_{1/2}$,
$\nu_{1/4}$, \dots\ arise from it by repeated binomial thinning; and
$\nu_{2^{-j}}$ has total variation at most $\exp(2k/2^j)$. For a positive
measure on levels at least $d$, the mass left at zero after thinning to the
rate $2^{-J}$ is at most $(1-2^{-J})^d$ times its total mass, which
thinning preserves; under the same hypotheses this is at most
$\exp(2^{-J}[2k-d])$. Lemma~\ref{thin} is a substitute for signed measures,
obtained by applying the Cauchy--Schwarz inequality to generating functions
once for each halving.

Both logarithms in the theorem come from Lemma~\ref{thin}. Compared with
the positive case it replaces, inside the bracket, $d$ by $d/(J+1)$ and
$2k$ by $2k(J+1)$, where $J+1$ is the number of dyadic scales between $1$
and $u=2^{-J}$. Decay requires $u\,d/(J+1)$ to be at least a constant,
which forces $u$ to be at least about $L(d)/d$. Since \eqref{near} costs
$2uE$ we take $u$ as small as this allows, so $J+1$ is about $L(d)$, and
then $k(J+1)$ may be at most about $d/(J+1)$, that is, $k$ about
$d/L(d)^2$. The contradiction above
bounds $E$ from below by a constant times the smaller of $k+1$ and $1/u$,
which is $k+1$. The second proof, in Section~6, avoids Lemma~\ref{thin} and
loses the same two logarithms in a different way.

The bounds of Meyer and of Ivanisvili and Nazarov quoted above already
have rate of order $d$ for times $t\ge1$, the latter with a constant in
front. The difficulty is at short times: rate $d$ means decay by a constant
factor already at $t$ of order $1/d$. The proof above works at noise $u$
of order $L(d)/d$.

\subsection*{Organization}
Section~2 proves the erasure estimate and Section~3 the thinning lemma.
Section~4 proves \eqref{energy}, and Section~5 deduces
Theorem~\ref{main} from it. Section~6 gives the second proof of
\eqref{energy}, Section~7 the upper bound for the rate, and Section~8
records what has been verified, and how.

\section{Random erasures}
This section bounds the total variation of the level distribution of the
coefficients $\widehat f(S)\widehat h(S)$ after a random erasure of
coordinates. Here $h$ is a power of a polynomial of low degree.

Let $f$ be real with $\|f\|_p\le1$, let $g$ be a real polynomial of degree
at most $k$ with $\|g\|_2\le1$, and put $h=M_b(g)$. Define a signed measure
on subsets of $[n]$ by $\mu(S)=\widehat f(S)\widehat h(S)$. For
$0\le\delta\le1$ let $T\subseteq[n]$ contain each index independently with
probability $\delta$, and define a signed measure on $\{0,\dots,n\}$ by
\[
 \nu_\delta(l)=\sum_S\mu(S)\Pr\bigl(|S\cap T|=l\bigr).
\]
\begin{lem}\label{erasure}
$\sum_l|\nu_\delta(l)|\le(1+2\delta)^{k/q}\le e^{2k\delta}$.
\end{lem}
\begin{proof}
We use the fourth-moment form of Bonami's inequality: for every real
function $v$ on a cube,
\begin{equation}\label{bonami}
 \|v\|_4^2\le\sum_S3^{|S|}\widehat v(S)^2 .
\end{equation}
Indeed, write $v=A+x_nB$ with $A,B$ not depending on $x_n$. Averaging over
$x_n$ and applying the Cauchy--Schwarz inequality gives
$\|v\|_4^4=\E(A^4+6A^2B^2+B^4)\le(\|A\|_4^2+3\|B\|_4^2)^2$, and
\eqref{bonami} follows by induction on $n$.

Fix $T$. Write $x$ for the signs outside $T$ and $y$ for those in $T$, and
$f_x,g_x,h_x$ for the functions of $y$ obtained by fixing $x$. For
$U\subseteq T$, orthogonality in $x$ gives
\[
 \sum_{S:\,S\cap T=U}\mu(S)=\E_x\,\widehat{f_x}(U)\,\widehat{h_x}(U).
\]
Hence, by the triangle inequality, the Cauchy--Schwarz inequality in $U$
and Parseval's identity,
\[
 \sum_l|\nu_\delta(l)|\le\E_T\sum_{U\subseteq T}
 \Bigl|\sum_{S\cap T=U}\mu(S)\Bigr|\le\E_{T,x}\|f_x\|_2\|h_x\|_2 .
\]
Since $p\ge2$ we have $\|f_x\|_2\le\|f_x\|_p$, and
$\E_{T,x}\|f_x\|_p^p=\|f\|_p^p\le1$. Also
$\|h_x\|_2^q=(\E_y|g_x|^{2b})^{q/2}=\|g_x\|_{2b}^2$. H\"older's inequality
in $(T,x)$ with exponents $p$ and $q$ therefore gives
\[
 \sum_l|\nu_\delta(l)|\le\bigl(\E_{T,x}\|g_x\|_{2b}^2\bigr)^{1/q}.
\]
As $2b\le4$, \eqref{bonami} applied to $g_x$ and Parseval's identity in
$x$ give
\[
 \E_{T,x}\|g_x\|_{2b}^2\le\E_T\sum_S3^{|S\cap T|}\widehat g(S)^2
 =\sum_S(1+2\delta)^{|S|}\widehat g(S)^2\le(1+2\delta)^k .\qedhere
\]
\end{proof}
The lemma does not use any tail property. Note that
\begin{equation}\label{gen}
 \sum_l\nu_\delta(l)\,w^l=\sum_S\mu(S)(1-\delta+\delta w)^{|S|}
 =\E\,h\,T_{1-\delta+\delta w}f ,
\end{equation}
so that $\nu_\delta(0)=\E\,h\,T_{1-\delta}f$.

\section{Signed measures under thinning}
The lemma of this section concerns signed measures on $\{0,\dots,n\}$
only. It turns bounds for the total variation along a sequence of binomial
thinnings into a bound for the mass at zero. We then apply it to the
measures of Section~2.

\begin{lem}\label{thin}
Let $\sigma_0$ be a signed measure on $\{0,\dots,n\}$ supported on
$\{d,\dots,n\}$. Obtain $\sigma_{j+1}$ from $\sigma_j$ by spreading the
mass at each $l$ according to the binomial law with parameters $l$ and
$\frac12$. Suppose $\sum_l|\sigma_j(l)|\le\exp(B/2^j)$ for $0\le j\le J$.
Then
\[
 |\sigma_J(0)|\le\exp\Bigl(2^{-J}\Bigl[B(J+1)-\frac{d}{J+1}\Bigr]\Bigr).
\]
\end{lem}
\begin{proof}
Put $A_j(w)=\sum_l|\sigma_j(l)|w^l$ for $0\le w\le1$. The binomial theorem
gives $A_{j+1}(w)\le A_j\bigl(\frac{1+w}{2}\bigr)$, and the Cauchy--Schwarz
inequality gives $A_j(v)^2\le A_j(1)A_j(v^2)$. Hence
\[
 A_{j+1}(w)^2\le A_j(1)\,A_j\Bigl(\bigl(\tfrac{1+w}{2}\bigr)^2\Bigr).
\]
Let $w_J=0$ and $w_j=\bigl(\frac{1+w_{j+1}}{2}\bigr)^2$. Iterating,
\[
 |\sigma_J(0)|^{2^J}=A_J(w_J)^{2^J}\le A_0(w_0)\prod_{j<J}A_j(1)^{2^j}
 \le w_0^d\,e^{B(J+1)},
\]
since $A_0(w_0)\le w_0^dA_0(1)$. With $a_j=1-w_j$ we have $a_J=1$ and
$a_j=a_{j+1}(1-a_{j+1}/4)$, so
$1/a_j=1/a_{j+1}+1/(4-a_{j+1})\le1/a_{j+1}+1$. Thus $a_0\ge1/(J+1)$ and
$w_0^d\le e^{-d/(J+1)}$.
\end{proof}

For a $d$-tail $f$ the measures $\sigma_j=\nu_{2^{-j}}$ of Section~2
satisfy the hypotheses with $B=2k$: $\nu_1$ is supported on levels at
least $d$, halving the retention probability thins each retained index
independently with probability $\frac12$, and the bound on the total mass
is Lemma~\ref{erasure}. Hence, for every $J\ge0$,
\begin{equation}\label{decay}
 \bigl|\E\,M_b(g)\,T_{1-2^{-J}}f\bigr|
 \le\exp\Bigl(2^{-J}\Bigl[2k(J+1)-\frac{d}{J+1}\Bigr]\Bigr).
\end{equation}

\section{A function of small energy}
We now prove the main estimate \eqref{energy}. Two elementary facts are
prepared first: a two-point inequality relating $\Phi$ and $M_{p/2}$, and
its consequence \eqref{near}, that small energy keeps
$\E\,\Phi(f)\,T_{1-u}f$ close to one. The proof then plays \eqref{near}
against the decay \eqref{decay}.

Let $f$ be a real $d$-tail with $\|f\|_p=1$, and $H$, $E$ as in
Section~1. Put $\Phi(f)=M_{p-1}(f)=M_b(H)$, so that $\E \Phi(f)f=1$ and
$\|\Phi(f)\|_q=1$. For real $v,w$,
\begin{equation}\label{twopoint}
 \frac{4(p-1)}{p^2}\,\bigl|M_{p/2}(v)-M_{p/2}(w)\bigr|^2
 \le\bigl(\Phi(v)-\Phi(w)\bigr)(v-w)
 \le2\,\bigl|M_{p/2}(v)-M_{p/2}(w)\bigr|^2 .
\end{equation}
For the lower bound integrate the derivative of $M_{p/2}$ between $v$ and
$w$ and apply the Cauchy--Schwarz inequality, using
$(M_{p/2}')^2=\frac{p^2}{4(p-1)}\Phi'$. For the upper bound let $r=|v|$,
$t=|w|$. If $v,w$ have the same sign the middle term is
$r^p+t^p-r^{p-1}t-t^{p-1}r\le(r^{p/2}-t^{p/2})^2$, since
$r^{p-1}t+t^{p-1}r\ge2(rt)^{p/2}$. If they have opposite signs it is
$r^p+t^p+r^{p-1}t+t^{p-1}r\le2(r^p+t^p)\le2(r^{p/2}+t^{p/2})^2$.

For $0\le u\le1$ the operator $K=T_{1-u}$ is a symmetric Markov operator.
For a stationary pair $(X,Y)$ with transition $K$,
$\E \Phi(f)(I-K)f=\tfrac12\E(\Phi(f(X))-\Phi(f(Y)))(f(X)-f(Y))$ and
$\E H(I-K)H=\tfrac12\E(H(X)-H(Y))^2$. By the upper bound in
\eqref{twopoint},
\begin{equation}\label{near}
 1-\E \Phi(f)\,T_{1-u}f\le2\,\E H(I-T_{1-u})H\le2uE ,
\end{equation}
where the last step uses $1-(1-u)^j\le uj$ on each Fourier level.

\begin{proof}[Proof of \eqref{energy}]
\emph{Step 1: the parameters.}
Let $J\ge0$ be maximal with $2^J(J+1)\le d$, and put $m=J+1$ and
$u=2^{-J}$. Then $m\le L(d)$ and, by maximality,
$d<2^{J+1}(J+2)\le4m\,2^J$, so
\[
 \frac md\le u<\frac{4m}{d}.
\]

\emph{Step 2: decay.}
Let $k=\lfloor d/(4m^2)\rfloor$ and let $g$ be the orthogonal projection
of $H$ onto polynomials of degree at most $k$. Then $\|g\|_2\le1$, and
\eqref{decay} gives
\[
 \bigl|\E\,M_b(g)\,T_{1-u}f\bigr|\le\exp\Bigl(u\Bigl[\frac{d}{2m}-\frac
 dm\Bigr]\Bigr)=\exp\Bigl(-\frac{ud}{2m}\Bigr)\le e^{-1/2}.
\]

\emph{Step 3: approximation.}
On the other hand $\|H-g\|_2^2\le E/(k+1)$. The mean value theorem gives
$|M_b(v)-M_b(w)|\le b\,|v-w|\,(|v|+|w|)^{b-1}$, and H\"older's inequality
with $\frac1q=\frac12+\frac{b-1}{2}$ gives
\[
 \|\Phi(f)-M_b(g)\|_q\le b\,\|H-g\|_2\,\bigl\||H|+|g|\bigr\|_2^{\,b-1}
 \le b\,2^{b-1}\sqrt{E/(k+1)}<4\sqrt{E/(k+1)} .
\]

\emph{Step 4: conclusion.}
Since $T_{1-u}$ is a contraction of $L^p$, \eqref{near} yields
\[
 1\le e^{-1/2}+2uE+4\sqrt{E/(k+1)} .
\]
Suppose $E\le d/(1024m^2)$. Then $2uE<\frac{8m}{d}\cdot\frac{d}{1024m^2}
\le\frac1{128}$, and since $k+1>d/(4m^2)$ we get
$4\sqrt{E/(k+1)}<4\sqrt{1/256}=\frac14$. But
$e^{-1/2}+\frac1{128}+\frac14<1$. Hence $E>d/(1024m^2)\ge d/(1024L(d)^2)$.
\end{proof}

\section{The generator and the semigroup}
Theorem~\ref{main} follows from \eqref{energy} in three short steps: the
pairing inequality for real functions, its extension to values in a
Hilbert space by averaging over Gaussian directions, and integration in
time.

\begin{proof}[Proof of Theorem~\ref{main}]
Write $x^{(i)}$ for $x$ with its $i$th sign reversed. Since
$Dv(x)=\frac12\sum_i(v(x)-v(x^{(i)}))$, for real $u,v$ we have
$\E\,u\,Dv=\frac14\sum_i\E(u(x)-u(x^{(i)}))(v(x)-v(x^{(i)}))$. Applying the
lower bound in \eqref{twopoint} on each edge gives, for real $f$,
\[
 \E \Phi(f)\,Df\ge\frac{4(p-1)}{p^2}\,\E\,H\,DH .
\]
With \eqref{energy} and homogeneity this proves \eqref{pair} for real
scalar $d$-tails.

For values in a Hilbert space, take the underlying real inner product and
restrict to the finite-dimensional real span of the values of $f$. Let $G$
be a standard Gaussian vector in that span. Each real function
$\ip Gf$ is a $d$-tail. For fixed vectors $v,w$, projecting $w$ onto the
line of $v$ gives
\[
 \E_G\Phi(\ip Gv)\ip Gw=m_p\|v\|^{p-2}\ip vw,\qquad
 \E_G|\ip Gv|^p=m_p\|v\|^p ,
\]
where $m_p$ is the $p$th absolute moment of a standard real Gaussian
variable; both hold also at $v=0$. Averaging the scalar inequality for
$\ip Gf$ over $G$ and cancelling $m_p$ gives \eqref{pair}.

The function $f_t=e^{-tD}f$ is again a $d$-tail, and since $p\ge2$,
\[
 \frac{d}{dt}\|f_t\|_p^p=-p\,\re\,\E\ip{\|f_t\|^{p-2}f_t}{Df_t}
 \le-p\lambda_{p,d}\|f_t\|_p^p .
\]
Integration gives the first part of \eqref{heat}. The second follows from
\eqref{pair} and H\"older's inequality, since
$\bigl\|\,\|f\|^{p-2}f\bigr\|_q=\|f\|_p^{p-1}$.
\end{proof}

\section{A second proof by the maximum principle}
The thinning lemma can be replaced by a complex-analytic argument. It
gives \eqref{energy} in the form $E\ge c\,d/\log^2(ed)$ with a much smaller
absolute constant $c$, and we include it because it uses the bounds of
Section~2 differently. Logarithms in this section are natural. Let $f$ be a
real $d$-tail with $\|f\|_p=1$, let $g$ have degree at most $k$ and
$\|g\|_2=1$, and let $F(z)=\E\,M_b(g)\,T_zf$, a polynomial divisible by
$z^d$. By \eqref{gen} and Lemma~\ref{erasure}, for $0<\delta\le1$,
\begin{equation}\label{disk}
 |F(z)|\le e^{2k\delta}\qquad\text{if }|z-(1-\delta)|\le\delta .
\end{equation}
Moreover $\|M_b(g)\|_2=\|g\|_{2b}^b\le3^{kb/2}\le3^k$ by \eqref{bonami},
and $\|T_zf\|_2\le|z|^d\|f\|_2\le|z|^d$ for $|z|\le1$, so
\begin{equation}\label{origin}
 |F(z)|\le3^k|z|^d\qquad\text{if }|z|\le1 .
\end{equation}

Thus $F$ is bounded in the disks through $1$ that are tangent there to the
unit circle, by a constant that is of order one only in the small disks,
with no comparable bound in a full neighbourhood of $1$; and it is small
where $|z|$ is appreciably less than $1$. The lemma below carries enough of
this smallness to the point $1-s$, at distance of order $1/d$ from $1$, to
keep $|F(1-s)|$ below a constant less than one. It uses the maximum
principle in a sector with vertex $1$ whose opening is slightly less than
a half-plane.
Put
\[
 \Lambda=\log(ed),\qquad\eta=\frac1{4\Lambda},\qquad s=\frac1{64d},\qquad
 \theta=\arccos\eta,\qquad\alpha=\frac{\pi}{2\theta},\qquad
 a=\frac{e^{-3/2}}{512}.
\]
\begin{lem}\label{sector}
If $k\le a\,d\,\eta^2$, then $|F(1-s)|\le e^{-a/2}$.
\end{lem}
\begin{proof}
Write $u=1-z$ and work in the sector $0<|u|\le\eta$, $|\arg u|\le\theta$.
Put $x=\re u$. Then $x\ge\eta|u|$. With $\delta=|u|^2/(2x)$ we have
$\delta\le|u|/(2\eta)\le\tfrac12$ and
$|\delta-u|^2=\delta^2-2\delta x+|u|^2=\delta^2$, so $z$ lies on the circle
of radius $\delta$ about $1-\delta$. By \eqref{disk},
\begin{equation}\label{side}
 |F(1-u)|\le\exp\bigl(k|u|^2/x\bigr)\le\exp\bigl(kx/\eta^2\bigr).
\end{equation}
Let $\xi=(u/\eta)^\alpha$, with the branch that is positive on the positive
axis; it extends continuously by $0$ to $u=0$. Consider
\[
 B(u)=F(1-u)\exp\Bigl(-\frac{ku}{\eta^2}+\frac{d\eta}{8}\,(\xi+\xi^3)\Bigr).
\]
It is holomorphic in the open sector and continuous on the closed sector.
We show $|B|\le1$ on the boundary.

On the two straight sides $\arg\xi=\pm\pi/2$, so $\xi+\xi^3$ is purely
imaginary and $|B|=|F(1-u)|e^{-kx/\eta^2}\le1$ by \eqref{side}. At the
vertex this holds by continuity.

On the arc $|u|=\eta$ write $\xi=e^{i\varphi}$ with $|\varphi|\le\pi/2$.
Then $\re(\xi+\xi^3)=2\cos\varphi\cos2\varphi$. If $|\varphi|\ge\pi/4$ this
is nonpositive and \eqref{side} again gives $|B|\le1$. If $|\varphi|<\pi/4$
then $|\arg u|<\pi/4$ because $\alpha>1$, so
\[
 |1-u|^2=1-2\eta\cos(\arg u)+\eta^2\le1-\sqrt2\,\eta+\eta^2\le1-\eta ,
\]
as $\eta\le\tfrac14$. The hypothesis gives $k\log3\le d\eta/4$. By
\eqref{origin},
\[
 |F(1-u)|\le\exp\bigl(k\log3-d\eta/2\bigr)\le e^{-d\eta/4}.
\]
Since $\re(\xi+\xi^3)\le2$ and $\re(-ku/\eta^2)\le0$, we get $|B|\le1$
here as well.

By the maximum principle $|B(s)|\le1$; note $s/\eta=\Lambda/(16d)\le1/16$. At
$u=s$ the number $\xi$ is positive, so
\[
 |F(1-s)|\le\exp\Bigl(\frac{ks}{\eta^2}-\frac{d\eta}{8}\,\xi\Bigr)
 =\exp\Bigl(\frac{k}{64d\eta^2}-\frac{1}{512}\,(s/\eta)^{\alpha-1}\Bigr).
\]
Now $\alpha-1=\arcsin\eta/\arccos\eta\le2\eta$ for $\eta\le\tfrac14$, and
$\log(\eta/s)=\log(16d/\Lambda)\le3\Lambda$. Hence
$(s/\eta)^{\alpha-1}\ge e^{-6\eta\Lambda}=e^{-3/2}$. The exponent is at most
$a/64-a\le-a/2$.
\end{proof}

To conclude, set $\Delta=1-e^{-a/2}$, $A=512/\Delta^2$ and
$k=\lfloor AE\rfloor$, and let $g_0$ be the projection of $H$ onto degrees
at most $k$. Then $\|H-g_0\|_2^2\le E/(k+1)<1/A$, so $g_0\ne0$, and
$g=g_0/\|g_0\|_2$ satisfies $\|H-g\|_2^2=2(1-\|g_0\|_2)\le2/A$. As in
Section~4, $\|\Phi(f)-M_b(g)\|_q\le4\sqrt{2/A}=\Delta/4$. If
$E\le a\,d\,\eta^2/A$ then $k\le a\,d\,\eta^2$, so
Lemma~\ref{sector} gives $|F(1-s)|\le1-\Delta$, while \eqref{near} with
$u=s$ gives $F(1-s)\ge1-2sE-\Delta/4\ge1-\Delta/2$ because
$2sE\le a\eta^2/(32A)\le\Delta/4$. This contradiction shows
$E>\frac{a}{16A}\,d/\log^2(ed)$.

\section{An upper bound for the rate}
For $2\le p<\infty$ let
\[
 A_p(d)=\inf\ \frac{\E\,|f|^{p-2}f\,Df}{d\,\E|f|^p},
\]
the infimum over all $n\ge d$ and all nonzero real $d$-tails $f$ on
$\{-1,1\}^n$. If $\|e^{-tD}f\|_p\le e^{-rt}\|f\|_p$ holds for all
$d$-tails and all $t\ge0$, then differentiating the $p$th power at $t=0$
gives $r\le d\,A_p(d)$. Theorem~\ref{main} says
$A_p(d)\ge\frac{p-1}{256p^2}L(d)^{-2}$.

\begin{thm}\label{upper}
For every fixed $p\ge2$,
\[
 A_p(d)\le\frac2p+O_p\Bigl(\sqrt{\frac{\log(d+1)}{d}}\Bigr).
\]
\end{thm}

A character of order $d$ gives $A_p(d)\le1$ for every $p$, which settles $p=2$. Let $p>2$. Logarithms
are natural. We first construct functions on the Gaussian line and then
transfer them to the cube. Let $\gamma$ be the standard Gaussian measure on
the line, $N=-\partial_x^2+x\partial_x$, and $\Phi(v)=|v|^{p-2}v$. A function
is a \emph{Gaussian $d$-tail} if it is orthogonal in $L^2(\gamma)$ to all
polynomials of degree less than $d$. Put
\[
 \sigma=\frac{p}{2(p-1)},\qquad\beta=1-\frac2p,\qquad
 \kappa=\sqrt{2p\log(d+1)},\qquad X=2\sqrt\sigma\,(\sqrt d+\kappa),\qquad
 \tau=\frac Xp .
\]

The idea is this. For an exponential $F_0=e^{\tau x}$, normalized in
$L^p(\gamma)$, the measure $F_0^p\,d\gamma$ is a Gaussian of variance one
centred at $X=p\tau$, and $\int F_0^{p-1}NF_0\,d\gamma=(p-1)X^2/p^2$. An
exponential is not a Gaussian $d$-tail, but it is close to one when $X$ is
large enough. After the change of weight $U$ below, the tail condition
becomes orthogonality to the Hermite functions $\psi_j$, $j<d$, which are
concentrated on $|x|\le2\sqrt{\sigma d}$, while $UF_0$ is a Gaussian bump
centred at $X$. Taking $X$ slightly larger than $2\sqrt{\sigma d}$ gives
$(p-1)X^2/p^2\approx4\sigma(p-1)d/p^2=2d/p$. The shift $\kappa$ makes the
overlap with the $\psi_j$ so small that removing it does not change the
ratio to leading order.

\subsection*{The tilt}
Let $F_0(x)=\exp(\tau x-X^2/(2p))$. Then $\int F_0^p\,d\gamma=1$, and
$F_0^p\,d\gamma$ is the normal law with mean $X$ and variance one. Since
$NF_0=(\tau x-\tau^2)F_0$,
\begin{equation}\label{tilt}
 \int F_0^{p-1}NF_0\,d\gamma=\tau X-\tau^2=(p-1)\tau^2
 =\frac2p\,(\sqrt d+\kappa)^2,\qquad\|NF_0\|_{L^p(\gamma)}=O_p(d).
\end{equation}

\subsection*{The correction}
Let $UF=e^{-x^2/(2p)}F$, so that
$\|UF\|_{L^p(dx)}=(2\pi)^{1/(2p)}\|F\|_{L^p(\gamma)}$. Let $H_j$ be the
Hermite polynomials with $e^{tx-t^2/2}=\sum_jH_j(x)t^j/j!$, and
\[
 \psi_j(x)=(2\pi\sigma)^{-1/4}e^{-x^2/(4\sigma)}H_j(x/\sqrt\sigma)/\sqrt{j!},
\]
an orthonormal system in $L^2(dx)$. Since
$\frac1{4\sigma}+\frac1{2p}=\frac12$, the function $UF$ is orthogonal to
$\psi_0,\dots,\psi_{d-1}$ in $L^2(dx)$ exactly when $F$ is a Gaussian
$d$-tail. Let $G=UF_0=e^{-(x-X)^2/(2p)}$, $c_j=\int G\psi_j\,dx$,
$C=\sum_{j<d}c_j\psi_j$ and
\begin{equation}\label{corrected}
 F=U^{-1}(G-C)=F_0-e^{-\beta x^2/2}P(x),
\end{equation}
where $P$ is a polynomial of degree less than $d$. Then $F$ is a Gaussian
$d$-tail.

\begin{lem}\label{corr}
$\|F-F_0\|_{L^p(\gamma)}=O_p(d^{-1/2})$ and
$\|N(F-F_0)\|_{L^p(\gamma)}=O_p(d^{1/2})$.
\end{lem}
\begin{proof}
Integrating the generating function of the $\psi_j$ against $G$ gives
\[
 \sum_{j\ge0}\frac{c_j}{\sqrt{j!}}\,t^j=K_p\exp\Bigl(-\frac{X^2}{2(p+2\sigma)}
 +\frac{2X\sqrt\sigma}{p+2\sigma}\,t+\frac{p-2\sigma}{2(p+2\sigma)}\,t^2\Bigr),
 \qquad K_p=(2\pi\sigma)^{-1/4}\sqrt{\frac{4\pi\sigma p}{p+2\sigma}} .
\]
All Taylor coefficients on the right are nonnegative because $p\ge2\sigma$.
Hence $c_j\ge0$, and for $j\ge1$ and $t=\sqrt j$ we get
$c_j\le\sqrt{j!}\,j^{-j/2}$ times the right-hand side at $t=\sqrt j$.
With $\sqrt{j!}\,j^{-j/2}\le e^{1/2}j^{1/4}e^{-j/2}$ and
$2\sigma/(p+2\sigma)=1/p$, completing the square gives, also for $j=0$,
\[
 0\le c_j\le e^{1/2}K_p\,(j+1)^{1/4}
 \exp\Bigl(-\frac{(\sqrt d+\kappa-\sqrt j)^2}{p}\Bigr)
 \le e^{1/2}K_p\,(j+1)^{1/4}(d+1)^{-2}\qquad(j<d),
\]
since $\kappa^2/p=2\log(d+1)$. The recurrences
$x\psi_j=\sqrt\sigma(\sqrt{j+1}\,\psi_{j+1}+\sqrt j\,\psi_{j-1})$ and
$2\sqrt\sigma\,\psi_j'=\sqrt j\,\psi_{j-1}-\sqrt{j+1}\,\psi_{j+1}$ give
$\|\psi_j\|_\infty^2\le2\|\psi_j\|_2\|\psi_j'\|_2=O_p(\sqrt{j+1})$, hence
$\|\psi_j\|_{L^p(dx)}=O_p((j+1)^{1/4})$. A direct computation gives
\[
 UNU^{-1}=-\partial_x^2+\beta x\partial_x+\frac{p-1}{p^2}x^2-\frac1p ,
\]
and applying the recurrences twice,
$\|UNU^{-1}\psi_j\|_{L^p(dx)}=O_p((j+1)^{5/4})$. Summing over $j<d$,
\[
 \|C\|_{L^p(dx)}=O_p\bigl(d\cdot d^{1/2}(d+1)^{-2}\bigr)=O_p(d^{-1/2}),
 \qquad\|UNU^{-1}C\|_{L^p(dx)}=O_p(d^{1/2}),
\]
and $F-F_0=-U^{-1}C$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{upper} on the Gaussian line]
By Lemma~\ref{corr}, $\int|F|^p\,d\gamma=1+O_p(d^{-1/2})$. By the mean
value theorem and H\"older's inequality,
$\|\Phi(F)-\Phi(F_0)\|_{q}\le(p-1)(\|F\|_p+\|F_0\|_p)^{p-2}\|F-F_0\|_p
=O_p(d^{-1/2})$, with norms in $L^q(\gamma)$ and $L^p(\gamma)$; also
$\|\Phi(F)\|_q=\|F\|_p^{p-1}=O_p(1)$. Write
\[
 \int\Phi(F)NF\,d\gamma-\int\Phi(F_0)NF_0\,d\gamma
 =\int(\Phi(F)-\Phi(F_0))NF_0\,d\gamma+\int\Phi(F)N(F-F_0)\,d\gamma .
\]
By \eqref{tilt} and Lemma~\ref{corr} both terms are $O_p(\sqrt d)$. Hence
\[
 \frac{\int\Phi(F)NF\,d\gamma}{d\int|F|^p\,d\gamma}
 =\frac2p\Bigl(1+\frac{\kappa}{\sqrt d}\Bigr)^2+O_p(d^{-1/2})
 =\frac2p+O_p\Bigl(\sqrt{\frac{\log(d+1)}{d}}\Bigr).\qedhere
\]
\end{proof}

\begin{proof}[Transfer to the cube]
Fix $p$ and $d$. For $n\ge d$ let $S_n=n^{-1/2}\sum_ix_i$ with law $\mu_n$,
and write $s$ for the real variable.
Let $P_n$ be the polynomial of degree less than $d$ with
\[
 \int s^me^{-\beta s^2/2}P_n\,d\mu_n=\int s^mF_0\,d\mu_n\qquad(0\le m<d),
\]
which exists and is unique because the Gram matrix is positive definite
($\mu_n$ has $n+1>d$ atoms and the weight is positive). Put
$F_n=F_0-e^{-\beta s^2/2}P_n$ and $f_n=F_n(S_n)$, so that
$\E\,S_n^mf_n=0$ for $m<d$. For $|B|=m<d$, symmetry of $f_n$ gives
$\widehat{f_n}(B)=\E f_n\,e_m/\binom nm$, where $e_m$ is the $m$th
elementary symmetric polynomial in $x_1,\dots,x_n$. Since $x_i^2=1$ on
the cube, Newton's identities make $e_m$ a polynomial of degree $m$ in
$\sum_ix_i$. Hence $\widehat{f_n}(B)=0$, and $f_n$ is a $d$-tail.

Since $\E e^{tS_n}\le e^{t^2/2}$, functions of $S_n$ bounded by a fixed
polynomial times a fixed exponential in $|s|$ are uniformly integrable; so
$\int g_n\,d\mu_n\to\int g\,d\gamma$ whenever $g_n\to g$ locally uniformly
with such a bound. By the central limit theorem the Gram systems converge
to the Gaussian one (the weight $e^{-\beta s^2/2}$ is bounded since
$p>2$), whose matrix is positive definite and whose solution is $P$ in
\eqref{corrected}. Hence $P_n\to P$ coefficientwise, and $F_n$ with its
first three derivatives converges locally uniformly to $F$, with a
common bound of that form. A Taylor expansion of
$F_n(s-2x_i/\sqrt n)$, summed over $i$ with $\sum_ix_i=\sqrt n\,s$ and
$\sum_ix_i^2=n$, gives at $s=S_n$
\begin{gather*}
 Df_n=\tfrac12\sum_i\bigl(F_n(s)-F_n(s-2x_i/\sqrt n)\bigr)
 =sF_n'(s)-F_n''(s)+R_n,\\
 |R_n|\le\frac{4}{3\sqrt n}\sup_{|y-s|\le2/\sqrt n}|F_n'''(y)| ,
\end{gather*}
and the supremum is again bounded by a fixed polynomial times a fixed
exponential. Therefore
\[
 \E|f_n|^p\to\int|F|^p\,d\gamma,\qquad
 \E\,\Phi(f_n)Df_n\to\int\Phi(F)NF\,d\gamma\qquad(n\to\infty),
\]
and the first limit is positive, since $F_0$ is not of the form
$e^{-\beta s^2/2}P$. Thus $A_p(d)$ is at most the ratio computed on the
Gaussian line.
\end{proof}

With $\kappa=0$ the same functions give smaller ratios numerically, for
example $0.538$ at $p=4$, $d=256$, where the bound with the shift is
about $1.00$; but the proof of Lemma~\ref{corr} uses the shift.

\section{Remarks and verification}
\subsection*{Where $p\ge2$ is used}
Mainly in $\|f_x\|_2\le\|f_x\|_p$ and in $2b\le4$, both in
Lemma~\ref{erasure}; also in $b\ge1$ (Section~4), in differentiating
$\|f_t\|_p^p$ (Section~5), in $\|f\|_2\le\|f\|_p$ (Section~6) and in
$\beta>0$ (Section~7). The argument says nothing for $p<2$, where the statement is false
\cite{hi}.

\subsection*{What Lean checks}
Theorem~\ref{main} and the estimate \eqref{energy} (with $\ge$) are
verified in Lean 4.37.0 against mathlib v4.37.0. The statement files
import only mathlib. In them a point of the cube is a function from
$n$ indices to truth values, with true standing for $-1$; the mean is
the uniform average; $\widehat f(S)$ is the mean of $f\chi_S$; a $d$-tail
is a function with $\widehat f(S)=0$ whenever $|S|<d$; the energy of $h$
is $\sum_S|S|\,\widehat h(S)^2$; $Df=\sum_S|S|\widehat f(S)\chi_S$ and
$e^{-tD}f=\sum_Se^{-t|S|}\widehat f(S)\chi_S$. The propositions, each for
all $n$, $d\ge1$, real $p\ge2$ and every $d$-tail $f$, are:
\begin{itemize}\setlength\itemsep{0pt}\sloppy
\item \texttt{HeatCube.EnergyBound} (file \texttt{ExpectedHeat}):
$\frac{d}{1024L(d)^2}\,\E|f|^p\le\sum_S|S|\,\widehat{M_{p/2}(f)}(S)^2$
for real $f$;
\item \texttt{HeatCube.HeatBound} (same file):
$\E|e^{-tD}f|^p\le\exp(-p\lambda_{p,d}t)\,\E|f|^p$ for real $f$ and
$t\ge0$, the $p$th power of the first inequality in \eqref{heat};
\item \texttt{HeatCube.PairingBound} and \texttt{HeatCube.GeneratorBound}
(file \texttt{ExpectedGenerator}): the inequality \eqref{pair} and
$\|Df\|_p\ge\lambda_{p,d}\|f\|_p$ for real $f$;
\item \texttt{HilbertHeatBound} and \texttt{HilbertGeneratorBound} in the
same namespace (file \texttt{ExpectedHilbert}): the heat and generator
bounds for $f$ with values in an arbitrary real inner product space;
\item \texttt{StandardHeatBound} (file \texttt{StandardStatement}): the first inequality in \eqref{heat} for real $f$, written out
with explicit finite sums and no definitions of ours;
\item \texttt{MathlibHeatBound} (file \texttt{MathlibStatement}): the
same inequality for the uniform probability measure on the cube, with
mathlib's integral and its $L^p$ seminorm \texttt{eLpNorm}.
\end{itemize}
The theorems of the same names in lower case prove them. The development
has 57 modules and every theorem depends only on the axioms
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

In addition the file \texttt{Challenge.lean} imports only mathlib and
states five results with mathlib's uniform measure, integral and
\texttt{eLpNorm}: the heat bound, the generator bound and \eqref{pair} for
real $f$, and the heat and generator bounds for $f$ with values in a real
inner product space. Lean's \texttt{lake comparator} accepted the proofs
against these statements, with Lean's kernel and the independent checkers
\texttt{nanoda} and \texttt{con-ron}, from a clean copy of the sources at
\url{https://github.com/bartcortooms/heat-smoothing-lean}. The
same project proves a time-dependent refinement and versions on product
probability spaces, which are not discussed here. The formal proof
follows Sections~2 to~5 with some changes of route; for example it uses
Young's inequality in Lemma~\ref{erasure}, which gives $(1+2\delta)^k$
in place of $(1+2\delta)^{k/q}$.

Not verified in Lean: the second proof of Section~6 and
Theorem~\ref{upper}.

\subsection*{Other checks}
Each of the two proofs was read line by line by AI systems independent of
the one that produced it, and the intermediate inequalities
(Lemmas~\ref{erasure} and~\ref{thin}, the comparison \eqref{twopoint} and
the bounds \eqref{disk}, \eqref{origin}) were tested numerically on random
instances. The proof of Theorem~\ref{upper} was read line by line by
three such systems, once in the form printed here. The functions $f_n$
were checked numerically to be exact $d$-tails on finite cubes, their
ratios to converge to the Gaussian ratio, and the value $0.538$ was
recomputed. The paper has not been read by a specialist.

\subsection*{Use of AI}
The proofs, the formalization and the text of this paper were produced
primarily by AI systems under the author's direction.

\end{document}